\documentclass[11pt]{amsart}
\usepackage[T1,OT1]{fontenc}
\DeclareTextCommand{\k}{OT1}[1]{{\fontencoding{T1}\selectfont\k{#1}}}
\DeclareTextCommand{\dj}{OT1}{{\fontencoding{T1}\selectfont\dj}}
\DeclareTextCommand{\DJ}{OT1}{{\fontencoding{T1}\selectfont\DJ}}
\DeclareTextCommand{\dh}{OT1}{{\fontencoding{T1}\selectfont\dh}}
\DeclareTextCommand{\DH}{OT1}{{\fontencoding{T1}\selectfont\DH}}
\DeclareTextCommand{\th}{OT1}{{\fontencoding{T1}\selectfont\th}}
\DeclareTextCommand{\TH}{OT1}{{\fontencoding{T1}\selectfont\TH}}
\DeclareTextCommand{\ng}{OT1}{{\fontencoding{T1}\selectfont\ng}}
\DeclareTextCommand{\NG}{OT1}{{\fontencoding{T1}\selectfont\NG}}
\usepackage[a4paper,top=3cm,bottom=3cm,left=2.5cm,right=2.5cm]{geometry}
\usepackage{amssymb,mathtools,bm,graphicx,microtype,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage{tikz,tikz-cd}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A K-unstable klt del Pezzo surface with large alpha-invariant},pdfauthor={Xian Wu}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\setlist[enumerate]{label=\textup{(\roman*)},itemsep=4pt,topsep=4pt}

\DeclareMathOperator{\lct}{lct}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Bs}{Bs}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Def}{Def}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AF}{\mathbb{A}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\XX}{\mathcal{X}}
\newcommand{\qsim}{\sim_{\QQ}}

\begin{document}

\title[A K-unstable klt del Pezzo surface with large alpha-invariant]
{A K-unstable klt del Pezzo surface\\ with large alpha-invariant}

\author{Xian Wu}
\email{scalarscales@gmail.com}

\date{\today}

\begin{abstract}
Recent work has determined the entire K-unstable $\alpha$-spectrum in dimensions $n \ge 3$ by constructing weighted hypersurfaces. As a complement to these results, we provide a K-unstable klt del Pezzo surface $X$ with $\alpha(X) = \frac{8}{15} < \frac{2}{3}$ via a partial $\QQ$-Gorenstein smoothing of a weighted hypersurface.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}
\label{sec:intro}

Let $X$ be an $n$-dimensional $\QQ$-Fano variety over $\CC$, that is, a normal projective variety with Kawamata log terminal (klt) singularities and ample anticanonical divisor $L := -K_X$. Tian's $\alpha$-invariant~\cite{Tia87}, expressed algebraically as the global log canonical threshold
\[
  \alpha(X) = \inf\bigl\{\lct(X, D) \;\big|\; 0 \le D \qsim -K_X\bigr\},
\]
gives a classical sufficient condition for K-stability: by Tian's criterion~\cite{Tia87} and its algebraic counterpart via the stability threshold $\delta(X)$~\cite{FO18,BJ20}, an $n$-dimensional $\QQ$-Fano variety $X$ is K-semistable if $\alpha(X) \ge \frac{n}{n+1}$ and uniformly K-stable if $\alpha(X) > \frac{n}{n+1}$.

To investigate the sharpness of Tian's threshold $\frac{n}{n+1}$, Liu and Zhuang~\cite{LZ22} constructed singular Fano varieties of dimension $n \gg 0$ with $\alpha(X) = \frac{n}{n+1}$ that are not K-polystable, as well as K-unstable Fano complete intersections of dimension $n$ with $\alpha(X) = \frac{n-1}{n}$, and posed the following question.

\begin{question}[{\cite[Question~1.6]{LZ22}}]
\label{ques:LZ22}
For $n \ge 2$, do there exist:
\begin{enumerate}
  \item K-semistable $\QQ$-Fano $n$-folds $X$ with $\frac{1}{n+1} < \alpha(X) < \frac{1}{n}$?
  \item K-unstable $\QQ$-Fano $n$-folds $X$ with $\frac{n-1}{n} < \alpha(X) < \frac{n}{n+1}$?
\end{enumerate}
\end{question}

Both parts of Question~\ref{ques:LZ22} have recently been settled affirmatively. In~\cite{Wu26}, it is shown that the $\alpha$-spectrum of $n$-dimensional K-polystable toric $\QQ$-Fano varieties is $\QQ \cap \bigl[\frac{1}{n+1}, \frac{1}{2}\bigr]$, answering Question~\ref{ques:LZ22}(i). In~\cite{LW26}, J.~Liu and the author constructed K-unstable $\QQ$-Fano weighted hypersurfaces of every dimension $n \ge 2$ with $\alpha(X) \in \bigl(\frac{n-1}{n}, \frac{n}{n+1}\bigr)$, answering Question~\ref{ques:LZ22}(ii); in dimension $2$, their example satisfies $\alpha(X) = \frac{5}{8}$ and $\frac{15}{16} \le \delta(X) \le \frac{105}{106}$. More recently, in~\cite{WZ26}, W.~Zeng and the author determined the entire $\alpha$-spectrum of K-unstable $\QQ$-Fano $n$-folds for $n \ge 3$ to be $\QQ \cap \bigl(0, \frac{n}{n+1}\bigr)$, while the surface case $n = 2$ remains open and appears to require different geometric constructions.

In this paper, we construct a new explicit two-dimensional example of a K-unstable klt del Pezzo surface with $\alpha(X) \in \bigl(\frac{1}{2}, \frac{2}{3}\bigr)$, obtained via partial $\QQ$-Gorenstein smoothing rather than directly as a weighted hypersurface, for which both $\alpha(X)$ and $\delta(X)$ are computed exactly.

\begin{theorem}
\label{thm:main}
There exists a K-unstable klt del Pezzo surface $X$ over $\CC$ with $K_X^2 = \frac{1}{63}$ and precisely two singular points $p, q$, having analytic types
\[
  (p \in X) \cong \{u^2 + v^3 + w^5 = 0\} / \mu_7(1,3,6) \cong \CC^2 / (\widetilde{I} \times \mu_7),
  \qquad
  (q \in X) \cong \tfrac{1}{9}(7,1),
\]
where $\widetilde{I} \subset \SL(2,\CC)$ is the binary icosahedral group, such that
\begin{equation}
\label{eq:main-invariants}
  \alpha(X) = \frac{8}{15} \in \left(\frac{1}{2}, \frac{2}{3}\right),
  \qquad
  \delta(X) = \frac{216}{263} < 1.
\end{equation}
Moreover, there is a unique effective $\QQ$-divisor $D \qsim -K_X$ attaining $\lct(X, D) = 8/15$, and the stability threshold $\delta(X)$ is computed by a single divisorial valuation $E$ centred at $p$.
\end{theorem}

\subsection*{Acknowledgements}
The explicit example presented in this paper was developed with input from ChatGPT 6 Sol and completed by the author in October~2026. In December~2026, AI tools were also used to refine the exposition in several places. The author has fully verified the example and all proofs, drafted the entire manuscript himself, and takes full responsibility for the correctness of all results and proofs, as well as for any remaining errors.

\section{Preliminaries}
\label{sec:prelim}

We work over $\CC$. A \emph{$\QQ$-Fano variety} is a normal projective variety $X$ with klt singularities and ample anticanonical $\QQ$-Cartier divisor $L := -K_X$; a two-dimensional $\QQ$-Fano variety is a \emph{klt del Pezzo surface}. All boundaries are effective $\QQ$-Cartier $\QQ$-divisors.

For a prime divisor $F$ over a normal $\QQ$-Gorenstein variety $X$, let $c_X(F) \subset X$ denote its centre on $X$, and let $A_X(F) := 1 + \ord_F(K_Y - \pi^* K_X)$ denote its log discrepancy, computed on any normal birational model $\pi \colon Y \to X$ extracting $F$. For a klt pair $(X, \Delta)$, an effective $\QQ$-Cartier $\QQ$-divisor $D$, and a closed point $z \in X$, the \emph{local} and \emph{global log canonical thresholds} are
\[
  \lct_z(X, \Delta; D) := \sup\bigl\{c \ge 0 \;\big|\; (X, \Delta + cD) \text{ is lc near } z\bigr\}
  = \inf_{z \in c_X(F)} \frac{A_{X,\Delta}(F)}{\ord_F(D)}
\]
and $\lct(X, \Delta; D) := \inf_{z \in X} \lct_z(X, \Delta; D)$, with the convention $a/0 = +\infty$ for $a > 0$. When $\Delta = 0$, we write $\lct_z(X, D) := \lct_z(X, 0; D)$ and $\lct(X, D) := \lct(X, 0; D)$. For a projective klt log Fano pair $(X, \Delta)$ (so $-(K_X + \Delta)$ is ample), the \emph{alpha invariant} is
\[
  \alpha(X, \Delta) := \inf\bigl\{\lct(X, \Delta; D) \;\big|\; 0 \le D \qsim -(K_X + \Delta)\bigr\},
\]
and we set $\alpha(X) := \alpha(X, 0)$.

Now let $X$ be an $n$-dimensional $\QQ$-Fano variety with $L = -K_X$, and let $F$ be a prime divisor on a projective birational model $\pi \colon Y \to X$. Following~\cite[Section~3]{BJ20}, the \emph{pseudo-effective threshold} and \emph{expected vanishing order} of $F$ with respect to $L$ are
\begin{equation}
\label{eq:TS}
\begin{aligned}
  T_X(F) &:= \sup\bigl\{u \ge 0 \;\big|\; \vol(\pi^* L - u F) > 0\bigr\}
           = \sup\bigl\{\ord_F(D) \;\big|\; 0 \le D \qsim L\bigr\}, \\
  S_X(F) &:= \frac{1}{L^n} \int_0^\infty \vol(\pi^* L - u F)\,du.
\end{aligned}
\end{equation}
We define the \emph{stability threshold} of $F$, the \emph{global stability threshold} of $X$, and the \emph{local stability threshold} at a closed point $p \in X$ by
\[
  \delta_X(F) := \frac{A_X(F)}{S_X(F)},
  \qquad
  \delta(X) := \inf_F \delta_X(F),
  \qquad
  \delta_p(X) := \inf_{p \in c_X(F)} \delta_X(F),
\]
where $F$ runs over all prime divisors over $X$. By~\cite{Fuj19,Li17,BJ20,LXZ22},
\begin{equation}
\label{eq:delta-criterion}
  X \text{ is K-semistable} \iff \delta(X) \ge 1.
\end{equation}

We recall three standard lemmas from~\cite{LW26,WZ26} that we will use repeatedly.

\begin{lemma}[{\cite[Lemma~2.10]{LW26}}]
\label{lem:finite-cover}
Let $\pi \colon \widetilde{X} \to X$ be a finite surjective quasi-\'etale morphism between normal varieties (or normal complex-analytic germs) with $\QQ$-Cartier canonical divisors, so that $K_{\widetilde{X}} = \pi^* K_X$, and let $D \ge 0$ be an effective $\QQ$-Cartier $\QQ$-divisor on $X$ with $\widetilde{D} := \pi^* D$.
\begin{enumerate}
  \item Let $F$ be a prime divisor over $X$, and let $\widetilde{F}$ be a prime divisor over $\widetilde{X}$ dominating $F$ with ramification index $e \ge 1$. Then
  \[
    \ord_{\widetilde{F}}(\widetilde{D}) = e \ord_F(D),
    \qquad
    A_{\widetilde{X}}(\widetilde{F}) = e A_X(F).
  \]
  \item One has $\lct(X, D) = \lct(\widetilde{X}, \widetilde{D})$. Moreover, if $z \in X$ and $\widetilde{z} \in \widetilde{X}$ satisfy $\pi^{-1}(z) = \{\widetilde{z}\}$, then $\lct_z(X, D) = \lct_{\widetilde{z}}(\widetilde{X}, \widetilde{D})$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Lemma~8.10(1)]{Kol97}, \cite[Lemma~2.11]{LW26}}]
\label{lem:mult}
Let $(z \in X)$ be a smooth germ and let $D$ be an effective $\QQ$-divisor on $X$. Then
\[
  \lct_z(X, D) \ge \frac{1}{\mult_z(D)},
\]
with the convention $1/0 = +\infty$.
\end{lemma}

\begin{lemma}[{\cite[Proposition~2.13]{LW26}, \cite[Lemma~2.11]{WZ26}}]
\label{lem:local}
Let $X$ be a $\QQ$-Fano variety, let $p \in X$ be a closed point, and let $\sigma \colon Y \to X$ be a projective birational morphism of normal varieties whose exceptional locus is a single prime divisor $E$ with $\sigma^{-1}(p) = E$. Assume that $(Y, E)$ is plt, that $-E$ is $\sigma$-ample, and that the different $\Delta_E := \Diff_E(0)$ satisfies
\[
  \alpha(E, \Delta_E) \ge 1.
\]
\begin{enumerate}
  \item For every effective $\QQ$-Cartier $\QQ$-divisor $D$ on $X$,
  \[
    \lct_p(X, D) = \frac{A_X(E)}{\ord_E(D)}.
  \]
  \item One has
  \[
    \alpha_p(X) = \frac{A_X(E)}{T_X(E)},
    \qquad
    \delta_p(X) = \frac{A_X(E)}{S_X(E)}.
  \]
  In particular, if $\delta_p(X) < 1$, then $\delta(X) = \delta_p(X)$.
\end{enumerate}
\end{lemma}

\begin{remark}
Part~(i) of Lemma~\ref{lem:local} is established in the proof of~\cite[Proposition~2.13]{LW26}, while the global consequence $\delta(X) = \delta_p(X)$ when $\delta_p(X) < 1$ is proved in~\cite[Lemma~2.11]{WZ26} via Koll\'ar--Shokurov connectedness and compatible bases.
\end{remark}

\section{The central surface and its partial \texorpdfstring{$\QQ$}{Q}-Gorenstein smoothing}
\label{sec:central}

Let $\PP := \PP(7, 64, 45, 27)_{x,u,v,w}$ with $\OO_{\PP}(1)$ denoted by $H$, and let $X_0 \subset \PP$ be the hypersurface of weighted degree $135$ defined by
\[
  x u^2 + v^3 + w^5 = 0.
\]
Write $R_0 := \CC[x,u,v,w]/(x u^2 + v^3 + w^5)$ for its weighted homogeneous coordinate ring.

\begin{proposition}
\label{prop:central}
The hypersurface $X_0 \subset \PP(7, 64, 45, 27)$ is a well-formed normal del Pezzo surface satisfying
\[
  -K_{X_0} \sim 8 H|_{X_0}, \qquad K_{X_0}^2 = \frac{1}{63}.
\]
\end{proposition}

\begin{proof}
As a linear polynomial in $x$, the equation $x u^2 + v^3 + w^5$ has coprime coefficients $u^2$ and $v^3 + w^5$ in $\CC[u,v,w]$, hence is irreducible. Thus $R_0$ is a three-dimensional hypersurface integral domain, so it is Cohen--Macaulay (in particular $S_2$). The Jacobian equations
\[
  u^2 = 2 x u = 3 v^2 = 5 w^4 = 0
\]
cut out the $x$-axis $\{u = v = w = 0\}$ on the affine cone $\Spec(R_0)$, which has codimension two. By Serre's criterion, $R_0$ is normal, and hence $X_0 = \Proj(R_0)$ is a normal projective surface.

Next we check well-formedness. Among the weights $(7, 64, 45, 27)$, the only pair with nontrivial greatest common divisor is $\gcd(45, 27) = 9$; every triple of weights is coprime. Hence $\PP$ is well-formed, and its singular locus consists of the coordinate points $p := [1:0:0:0]$, $r := [0:1:0:0]$, and the weighted line $L_{vw} := \{x = u = 0\} \cong \PP(45, 27) \cong \PP(5, 3)$. On $L_{vw}$, the defining equation reduces to $v^3 + w^5 = 0$, which cuts out a single point $q := [0:0:1:-1]$ (indeed, any two solutions $(1, w_1)$ and $(1, w_2)$ with $w_i^5 = -1$ differ by $w_2/w_1 \in \mu_5$, and $\mu_{45}$ acts on $w$ with weight $27$, which is coprime to $5$, so all five roots lie in a single $\mu_{45}$-orbit). Thus $X_0 \cap \Sing(\PP) = \{p, r, q\}$ has codimension two in $X_0$, showing that $X_0$ is well-formed~\cite[Section~6]{IF00}.

By adjunction for well-formed weighted hypersurfaces~\cite[6.14]{IF00},
\[
  K_{X_0} \sim (K_{\PP} + X_0)|_{X_0} \sim (-7 - 64 - 45 - 27 + 135) H|_{X_0} = -8 H|_{X_0}.
\]
Since $H|_{X_0}$ is ample, $-K_{X_0}$ is ample and $X_0$ is a del Pezzo surface with
\[
  K_{X_0}^2 = (-K_{X_0})^2 = (8 H|_{X_0})^2 = 64 \cdot 135 \cdot H^3
  = \frac{64 \cdot 135}{7 \cdot 64 \cdot 45 \cdot 27} = \frac{1}{63}. \qedhere
\]
\end{proof}

\begin{proposition}
\label{prop:sing}
The surface $X_0$ has precisely three singular points
\[
  p = [1:0:0:0], \qquad r = [0:1:0:0], \qquad q = [0:0:1:-1].
\]
All three are quotient singularities (in particular, $X_0$ is klt), with analytic models
\begin{equation}
\label{eq:three-models}
\begin{aligned}
  (p \in X_0) &\cong \{u^2 + v^3 + w^5 = 0\} / \mu_7(1,3,6) \cong \CC^2 / (\widetilde{I} \times \mu_7), \\
  (r \in X_0) &\cong \tfrac{1}{64}(1, 39), \\
  (q \in X_0) &\cong \tfrac{1}{9}(7, 1),
\end{aligned}
\end{equation}
where $\widetilde{I} \subset \SL(2,\CC)$ is the binary icosahedral group. Their canonical indices are $7, 8, 9$, respectively.
\end{proposition}

\begin{proof}
Since the Jacobian locus of the affine cone $\Spec(R_0)$ projects solely to $p$, and $X_0 \cap \Sing(\PP) = \{p, r, q\}$ by the proof of Proposition~\ref{prop:central} (note $[0:0:1:0], [0:0:0:1] \notin X_0$), we have $\Sing(X_0) \subseteq \{p, r, q\}$. We examine the standard affine charts at each point.

\smallskip
\noindent\emph{At $p = [1:0:0:0]$.}
Setting $x = 1$ gives the $E_8$ surface singularity $\widetilde{X}_p := \{u^2 + v^3 + w^5 = 0\} \subset \AF^3_{u,v,w}$ modulo $\mu_7$ acting with weights $(64, 45, 27) \equiv (1, 3, 6) \pmod{7}$. Because $\gcd(1,7) = \gcd(3,7) = \gcd(6,7) = 1$, the $\mu_7$-action on $\widetilde{X}_p \setminus \{0\}$ is free. Recall that $\widetilde{X}_p \cong \CC^2 / \widetilde{I}$, where $\widetilde{I} \subset \SL(2,\CC)$ is the binary icosahedral group of order $120$, whose fundamental invariants $(u, v, w)$ in $\CC[z_1, z_2]^{\widetilde{I}}$ have degrees $(30, 20, 12)$. The central scalar matrix $\operatorname{diag}(e^{\pi i/7}, e^{\pi i/7}) \in \GL(2,\CC)$ commutes with $\widetilde{I}$ and acts on $(u, v, w)$ by $(\zeta^{15}, \zeta^{10}, \zeta^6) = (\zeta, \zeta^3, \zeta^6)$, where $\zeta = e^{2\pi i/7}$. Since $-I \in \widetilde{I}$ and $\gcd(7, 120) = 1$, the subgroup $\widetilde{I} \times \mu_7 \subset \GL(2,\CC)$ contains no pseudo-reflections, and $(p \in X_0) \cong \CC^2/(\widetilde{I} \times \mu_7)$ is a quotient singularity. Moreover, the nowhere-vanishing canonical form $\eta_p := \Res \frac{du \wedge dv \wedge dw}{u^2 + v^3 + w^5}$ on $\widetilde{X}_p$ has $\mu_7$-weight $(1 + 3 + 6) - 2 \equiv 1 \pmod{7}$, so $\ind_p(K_{X_0}) = 7$.

\smallskip
\noindent\emph{At $r = [0:1:0:0]$.}
Setting $u = 1$ eliminates $x = -(v^3 + w^5)$, leaving $\AF^2_{v,w} / \mu_{64}(45, 27)$. Since $45 \cdot 37 \equiv 1 \pmod{64}$ and $27 \cdot 37 \equiv 39 \pmod{64}$, changing the generator of $\mu_{64}$ yields $\frac{1}{64}(1, 39) = \frac{1}{8^2}(1, 8\cdot 5 - 1)$, a cyclic quotient singularity of canonical index $64/\gcd(64, 1 + 39) = 8$.

\smallskip
\noindent\emph{At $q = [0:0:1:-1]$.}
On the $v = 1$ chart, $\mu_{45}$ acts on $(x, u, w)$ with weights $(7, 64, 27)$ and defining equation $F(x, u, w) := x u^2 + 1 + w^5 = 0$. At $(0, 0, w_0)$ with $w_0^5 = -1$, the stabilizer in $\mu_{45}$ is $\mu_9 = \{\xi \in \mu_{45} : \xi^{27} = 1\}$, acting on $(x, u, w)$ with weights $(7, 64, 27) \equiv (7, 1, 0) \pmod{9}$. Since $\partial F/\partial w|_{(0,0,w_0)} = 5 w_0^4 \neq 0$, the equivariant implicit function theorem eliminates $w$ and identifies $(q \in X_0)$ with $\frac{1}{9}(7, 1)$, of canonical index $9/\gcd(9, 7 + 1) = 9$.

All three points are quotient singularities (hence klt), so $\Sing(X_0) = \{p, r, q\}$.
\end{proof}

Recall that a cyclic quotient singularity of type $\frac{1}{dn^2}(1, dna - 1)$ with integers $d, n, a \ge 1$ and $\gcd(a, n) = 1$ is a \emph{T-singularity}~\cite[Proposition~3.10]{KSB88} and admits a one-parameter $\QQ$-Gorenstein smoothing~\cite[Example~5.9.1]{Wah81}, \cite[Propositions~5.7 and~5.9]{LW86}. For our Wahl singularity $(r \in X_0) \cong \frac{1}{64}(1, 39)$ ($d = 1$, $n = 8$, $a = 5$), the explicit local $\QQ$-Gorenstein smoothing is particularly transparent: writing $(y_1, y_2)$ for coordinates on $\CC^2$ with $\mu_{64}(1,39)$-action, the index-one cover is the $A_7$ singularity
\[
  Z_0 := \CC^2 / \mu_8(1, 7) \cong \{X Y - Z^8 = 0\} \subset \CC^3_{X, Y, Z}
\]
($X = y_1^8$, $Y = y_2^8$, $Z = y_1 y_2$), with residual $\mu_8 = \mu_{64}/\mu_8$ acting by
\[
  \xi \cdot (X, Y, Z) = (\xi X, \xi^{-1} Y, \xi^5 Z), \qquad \xi^8 = 1.
\]
The $\mu_8$-equivariant smoothing $\mathcal{Z} := \{X Y - Z^8 - t = 0\} \subset \CC^3 \times \DD_t$ (with trivial $\mu_8$-action on $t$) has smooth total space; for every $t \neq 0$, the fibre $Z_t$ is smooth and does not contain $(0,0,0)$, so $\mu_8$ acts freely on $Z_t$ and the quotient
\begin{equation}
\label{eq:local-smoothing}
  f_{\mathrm{loc}} \colon \XX_{\mathrm{loc}} := \mathcal{Z}/\mu_8 \longrightarrow \DD_t
\end{equation}
is a one-parameter $\QQ$-Gorenstein smoothing of $(r \in X_0)$ whose general fibre $Z_t/\mu_8$ is smooth.

\begin{proposition}
\label{prop:Qg-family}
There exists a projective flat $\QQ$-Gorenstein analytic family $f \colon \XX \to \DD$ over a sufficiently small complex disc $\DD = \{t \in \CC : |t| < \varepsilon\}$ with central fibre $\XX_0 \cong X_0$ satisfying the following properties:
\begin{enumerate}
  \item Near $p$ and $q$, the family $f$ is locally analytically isomorphic to the trivial product families $(X_0, p) \times \DD$ and $(X_0, q) \times \DD$.
  \item Near $r$, the family $f$ is locally analytically isomorphic to the $\QQ$-Gorenstein smoothing~\eqref{eq:local-smoothing}; in particular, $r$ is smoothed in $\XX_t$ for all $t \in \DD \setminus \{0\}$.
  \item For every $m \in \ZZ$, the relative reflexive power $\omega_{\XX/\DD}^{[-m]}$ is flat over $\DD$ and commutes with base change to every fibre: $\omega_{\XX/\DD}^{[-m]}|_{\XX_t} \cong \omega_{\XX_t}^{[-m]}$ for all $t \in \DD$. Moreover, $\mathcal{L} := \omega_{\XX/\DD}^{[-504]}$ is an $f$-ample line bundle.
\end{enumerate}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:sing}, $X_0$ is a del Pezzo surface with quotient singularities, so $H^2(X_0, T_{X_0}) = 0$ by~\cite[Proposition~3.1]{HP10}. In the deformation theory of $\QQ$-Gorenstein surfaces~\cite[Section~3]{Hac04} (see also~\cite[Section~3]{HP10}), $\QQ$-Gorenstein deformations of $X_0$ are governed by deformations of its canonical covering Deligne--Mumford stack $\XX_0^{\mathrm{can}} \to X_0$, whose local-to-global obstruction space is
\[
  H^2\bigl(\XX_0^{\mathrm{can}}, T_{\XX_0^{\mathrm{can}}}\bigr)
  \cong H^2(X_0, T_{X_0}) = 0.
\]
Consequently, the natural restriction morphism from the versal $\QQ$-Gorenstein deformation space of $X_0$ to $\prod_{x \in \{p,r,q\}} \Def^{\mathrm{QG}}(X_0, x)$ is smooth. Choosing the trivial deformations at $p, q$ and the smoothing~\eqref{eq:local-smoothing} at $r$ therefore lifts to a proper flat $\QQ$-Gorenstein analytic family $f \colon \XX \to \DD$ over a small disc $\DD$ satisfying~(i) and~(ii).

We next verify~(iii). Flatness of $\omega_{\XX/\DD}^{[-m]}$ over $\DD$ and the base-change isomorphism $\omega_{\XX/\DD}^{[-m]}|_{\XX_t} \cong \omega_{\XX_t}^{[-m]}$ are local statements on $\XX$. Away from $\{p, r, q\} \times \{0\}$, $f$ is smooth and $\omega_{\XX/\DD}$ is invertible; near $p$ and $q$, $f$ is locally a product by~(i), so $\omega_{\XX/\DD}^{[-m]}$ is the pullback of $\omega_{X_0}^{[-m]}$ from the first factor and hence $\DD$-flat and compatible with restriction to fibres. Near $r$, by~(ii) the family is $\pi_{\mathrm{loc}} \colon \mathcal{Z} \to \XX_{\mathrm{loc}} = \mathcal{Z}/\mu_8$, where $\mathcal{Z}$ is smooth and $\pi_{\mathrm{loc}}$ is \'etale away from the origin (of codimension~$3$). The relative canonical bundle $\omega_{\mathcal{Z}/\DD}$ is trivialized by the nowhere-vanishing $\mu_8$-semi-invariant $2$-form $\Omega = \Res \frac{dX \wedge dY \wedge dZ}{XY - Z^8 - t}$, which has $\mu_8$-weight $1 + (-1) + 5 \equiv 5 \pmod{8}$. For any $t_0 \in \DD$ and any $m \in \ZZ$, applying the exact functor $(\pi_{\mathrm{loc},*}(-))^{\mu_8}$ (in characteristic zero) to the exact sequence
\[
  0 \longrightarrow \omega_{\mathcal{Z}/\DD}^{\otimes(-m)}
  \xrightarrow{\ \cdot (t - t_0)\ }
  \omega_{\mathcal{Z}/\DD}^{\otimes(-m)}
  \longrightarrow \omega_{Z_{t_0}}^{\otimes(-m)} \longrightarrow 0
\]
yields the short exact sequence
\[
  0 \longrightarrow \omega_{\XX_{\mathrm{loc}}/\DD}^{[-m]}
  \xrightarrow{\ \cdot (t - t_0)\ }
  \omega_{\XX_{\mathrm{loc}}/\DD}^{[-m]}
  \longrightarrow \omega_{(\XX_{t_0}, r)}^{[-m]} \longrightarrow 0.
\]
Hence $\omega_{\XX/\DD}^{[-m]}$ is torsion-free (therefore flat) over the discrete valuation ring $\OO_{\DD, t_0}$ and restricts to $\omega_{\XX_{t_0}}^{[-m]}$ on every fibre (cf.\ Koll\'ar's condition in~\cite[Section~3]{Hac04}).

Finally, since the canonical indices of $p, r, q$ are $7, 8, 9$ with $\operatorname{lcm}(7, 8, 9) = 504$, the reflexive sheaf $\mathcal{L} := \omega_{\XX/\DD}^{[-504]}$ is locally free on $\XX$ (at $r$, $\Omega^{-504}$ is $\mu_8$-invariant because $8 \mid 504$). Its restriction $\mathcal{L}|_{X_0} \cong \OO_{X_0}(-504 K_{X_0})$ is ample by Proposition~\ref{prop:central}. By openness of ampleness in proper flat families, after shrinking $\DD$, $\mathcal{L}$ is $f$-ample and $f \colon \XX \to \DD$ is projective.
\end{proof}

\begin{corollary}
\label{cor:general-fibre}
After shrinking $\DD$, for every $t \in \DD \setminus \{0\}$ the fibre $X := \XX_t$ is a klt del Pezzo surface with $K_X^2 = K_{X_0}^2 = \frac{1}{63}$, whose singular locus consists precisely of the two preserved quotient singularities $p$ and $q$ of the same analytic types~\eqref{eq:three-models} as on $X_0$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:Qg-family}(i)--(ii), $X_t$ preserves the analytic types of $p$ and $q$ and is smooth in a neighbourhood of $r$ for $t \neq 0$. Since $X_0$ is smooth away from $\{p, r, q\}$ and smoothness is an open property in a proper flat family, after shrinking $\DD$ we have $\Sing(X_t) = \{p, q\}$ for all $t \in \DD \setminus \{0\}$; in particular $X_t$ has only quotient singularities and is klt. Because $\mathcal{L}_t := \mathcal{L}|_{X_t} \cong \OO_{X_t}(-504 K_{X_t})$ is ample, $X_t$ is a del Pezzo surface. Flatness of $f$ implies that the Hilbert polynomial
\[
  \chi\bigl(X_t, \mathcal{L}_t^{\otimes k}\bigr) = \frac{\mathcal{L}_t^2}{2} k^2 + O(k)
\]
is independent of $t \in \DD$. Comparing leading coefficients gives $\mathcal{L}_t^2 = \mathcal{L}_0^2$, and dividing by $504^2$ yields $K_{X_t}^2 = K_{X_0}^2 = 1/63$.
\end{proof}

\begin{remark}
\label{rem:why-smooth-r}
Smoothing $r$ is essential to achieve $\alpha > 1/2$. On the central surface $X_0$, the effective divisor $D_0 := \frac{8}{7}(x = 0)$ satisfies $D_0 \qsim 8 H|_{X_0} \sim -K_{X_0}$. Pulling $D_0$ back to the local $\mu_{64}$-cover $\CC^2_{v,w} \to (r \in X_0)$ gives $\widetilde{D}_0 = \frac{8}{7}(v^3 + w^5 = 0)$. The $(5, 3)$-weighted blow-up of $\CC^2_{v,w}$ at the origin extracts a divisor with log discrepancy $5 + 3 = 8$ along which $v^3 + w^5$ vanishes to order $15$. By Lemma~\ref{lem:finite-cover}(ii),
\[
  \alpha(X_0) \le \lct(X_0, D_0) \le \lct_r(X_0, D_0) = \lct_0(\CC^2, \widetilde{D}_0) \le \frac{8}{(8/7) \cdot 15} = \frac{7}{15} < \frac{1}{2}.
\]
The partial $\QQ$-Gorenstein smoothing removes precisely this destabilizing centre at $r$.
\end{remark}

\section{Extendable sections, the distinguished curve, and finite projections}
\label{sec:sections}

We keep the family $f \colon \XX \to \DD$ of Proposition~\ref{prop:Qg-family} (shrinking $\DD$ around $0$ whenever necessary). For a fixed $t \in \DD \setminus \{0\}$, we set $X := \XX_t$ and $L := -K_X$.

\begin{lemma}
\label{lem:sections}
After shrinking $\DD$, there exist relative sections $s_k \in H^0\bigl(\XX, \omega_{\XX/\DD}^{[-k]}\bigr)$ for $k \in \{7, 8, 9\}$ such that
\begin{equation}
\label{eq:extended-sections}
  s_7|_{X_0} = x^8, \qquad s_8|_{X_0} = u, \qquad s_9|_{X_0} = v w,
\end{equation}
under the identifications $H^0(X_0, \omega_{X_0}^{[-k]}) = H^0(X_0, \OO_{X_0}(8k)) = (R_0)_{8k}$. Moreover, $s_7, s_8, s_9$ have no common zero on $\XX_t$ for every $t \in \DD$.
\end{lemma}

\begin{proof}
Because $X_0 \subset \PP(7, 64, 45, 27)$ is well-formed, the standard affine covering charts of $X_0$ are \'etale in codimension one, so the reflexive sheaf $\OO_{X_0}(j)$ agrees with the graded-module sheaf $\widetilde{R_0(j)}$ for every $j \in \ZZ$. Since $R_0$ is a three-dimensional normal Cohen--Macaulay graded domain, local cohomology at the irrelevant ideal gives
\[
  H^0\bigl(X_0, \OO_{X_0}(j)\bigr) = (R_0)_j,
  \qquad
  H^1\bigl(X_0, \OO_{X_0}(j)\bigr) = 0
  \qquad \text{for all } j \in \ZZ.
\]
As $\deg(x u^2 + v^3 + w^5) = 135 > 72$, there are no relations in degrees at most $72$. Enumerating nonnegative integer solutions to $7a + 64b + 45c + 27e = d$ for $d \in \{56, 64, 72\}$ gives uniquely $(8,0,0,0)$, $(0,1,0,0)$, and $(0,0,1,1)$, respectively; hence
\[
  (R_0)_{56} = \CC x^8, \qquad (R_0)_{64} = \CC u, \qquad (R_0)_{72} = \CC v w.
\]

For each $k \in \{7, 8, 9\}$, let $\mathcal{F}_k := \omega_{\XX/\DD}^{[-k]}$. By Proposition~\ref{prop:Qg-family}(iii), $\mathcal{F}_k$ is a coherent sheaf on $\XX$ that is flat over $\DD$ and satisfies $\mathcal{F}_k|_{X_0} \cong \omega_{X_0}^{[-k]} \cong \OO_{X_0}(8k)$. Since $H^1(X_0, \OO_{X_0}(8k)) = 0$, Grauert's base-change theorem~\cite{Gra60} (see~\cite[Chapter~III, Theorem~3.4]{BS76}) implies that the natural restriction map
\[
  f_* \mathcal{F}_k \otimes k(0) \xrightarrow{\ \sim\ } H^0\bigl(X_0, \OO_{X_0}(8k)\bigr)
\]
is an isomorphism. After shrinking $\DD$, the central sections $x^8, u, vw$ therefore extend to relative sections $s_7, s_8, s_9$ satisfying~\eqref{eq:extended-sections}.

To verify the absence of common zeroes, note that $s_7^{72}, s_8^{63}, s_9^{56}$ are global sections of the line bundle $\mathcal{L} = \omega_{\XX/\DD}^{[-504]}$, whose common zero locus $W \subset \XX$ coincides with $\Supp(\operatorname{div}(s_7)) \cap \Supp(\operatorname{div}(s_8)) \cap \Supp(\operatorname{div}(s_9))$ and is a closed analytic subset of $\XX$. On $X_0$, a point in $W \cap X_0$ satisfies $x = u = vw = 0$ and $v^3 + w^5 = 0$, forcing $x = u = v = w = 0$, which is impossible. By properness of $f$, $f(W) \subset \DD$ is closed and avoids $0$; shrinking $\DD$ ensures $W = \varnothing$.
\end{proof}

\begin{proposition}
\label{prop:curve}
After shrinking $\DD$, for every $t \in \DD \setminus \{0\}$ let $X = \XX_t$ and let $B := \operatorname{div}(s_8|_X) \qsim 8L$. Denote by $\pi \colon (\widetilde{X}_p, 0_p) \to (X, p)$ and $\rho \colon (\CC^2, 0_q) \to (X, q)$ the local index-one quotient covers at $p$ and $q$. Then:
\begin{enumerate}
  \item $p \in B$; on $\widetilde{X}_p = \{u^2 + v^3 + w^5 = 0\}$ we have
  \begin{equation}
  \label{eq:s8-at-p}
    \pi^* s_8 = \bigl(\gamma(t) u + h_1(t, u, v, w)\bigr) \eta_p^{-8},
  \end{equation}
  where $\gamma(t) \neq 0$ and every monomial in the convergent power series $h_1$ has $(15, 10, 6)$-weight at least $22$; moreover, $\pi^* B \setminus \{0_p\}$ is smooth in a neighbourhood of $0_p$;
  \item $q \in B$, and $\rho^* B$ is smooth at $0_q$;
  \item $B$ is integral (reduced and irreducible) and $B \setminus \{p\}$ is smooth;
  \item $X \setminus B$ is smooth.
\end{enumerate}
\end{proposition}

\begin{proof}
We examine $s_8$ near $p$, near $q$, and away from $\{p, q\}$.

\smallskip
\noindent\emph{Step 1: Equivariant expansion at $p$ and $q$.}
By Proposition~\ref{prop:Qg-family}(i), near $p$ the local index-one cover of $\XX$ is the product $\widetilde{X}_p \times \DD$ with $\mu_7(1,3,6)$ acting trivially on $t$. Let $\eta_p = \Res \frac{du \wedge dv \wedge dw}{u^2 + v^3 + w^5}$ be the local generator of $\omega_{\widetilde{X}_p}$. Under $\mu_7(1,3,6)$, we have $\eta_p \mapsto \zeta \eta_p$ (Proposition~\ref{prop:sing}), so $\eta_p^{-8} \mapsto \zeta^{-8} \eta_p^{-8} = \zeta^{-1} \eta_p^{-8}$. Writing $\pi^* s_8 = g_p(t, u, v, w) \eta_p^{-8}$ for a convergent holomorphic power series $g_p$ on $\widetilde{X}_p \times \DD$, $\mu_7$-invariance requires $g_p \mapsto \zeta g_p$.

Observe that the $(15, 10, 6)$-weights satisfy $(15, 10, 6) \equiv (1, 3, 6) \pmod{7}$, so every monomial $u^a v^b w^c$ has $\mu_7$-weight congruent modulo~$7$ to its $(15, 10, 6)$-weight $15a + 10b + 6c$. Among nonnegative integers congruent to $1 \pmod{7}$ (namely $1, 8, 15, 22, \dots$), neither $1$ nor $8$ can be written as $15a + 10b + 6c$, and $15$ is achieved uniquely by $u$. Consequently,
\[
  g_p(t, u, v, w) = \gamma(t) u + h_1(t, u, v, w),
\]
where $\gamma(t)$ is holomorphic with $\gamma(0) \neq 0$ (since $s_8|_{X_0} = u$) and every term of $h_1$ has $(15, 10, 6)$-weight at least $22$. In particular, $g_p(t, 0, 0, 0) = 0$, so $p \in B_t$ for all $t \in \DD$, and $\gamma(t) \neq 0$ after shrinking $\DD$.

Similarly, near $q$ the local cover of $\XX$ is $\CC^2_{x,u} \times \DD$ with $\mu_9(7,1)$ acting trivially on $t$. The canonical generator $\eta_q := dx \wedge du$ transforms by $\eta_q \mapsto \omega^{7+1} \eta_q = \omega^{-1} \eta_q$ ($\omega = e^{2\pi i/9}$), so $\eta_q^{-8} \mapsto \omega^8 \eta_q^{-8} = \omega^{-1} \eta_q^{-8}$. Writing $\rho^* s_8 = g_q(t, x, u) \eta_q^{-8}$, $\mu_9$-invariance requires $g_q(t, \omega^7 x, \omega u) = \omega g_q(t, x, u)$. Checking all monomials $x^a u^b$ of degree at most $3$ shows that $7a + b \equiv 1 \pmod{9}$ holds only for $u$ (and never for $1$, nor in degrees $2$ or $3$). Thus
\[
  g_q(t, x, u) = c(t) u + h_2(t, x, u),
  \qquad h_2 \in (x, u)^4,
\]
with $c(0) \neq 0$ (since $s_8|_{X_0} = u$). In particular, $g_q(t, 0, 0) = 0$, so $q \in B_t$ for all $t \in \DD$. Shrinking $\DD$ so that $c(t) \neq 0$, we have $\frac{\partial g_q}{\partial u}(t, 0, 0) = c(t) \neq 0$, which proves that $\rho^* B_t$ is smooth in a fixed neighbourhood of $0_q$ (giving~(ii)), and hence its $\mu_9$-quotient $B_t$ is smooth in a fixed neighbourhood $U_q$ of $q$ in $\XX$.

\smallskip
\noindent\emph{Step 2: Punctured smoothness near $p$.}
Since $\frac{\partial g_p}{\partial u}(0, 0, 0, 0) = \gamma(0) \neq 0$, the implicit function theorem solves $g_p(t, u, v, w) = 0$ uniquely near $(0, 0, 0, 0)$ as $u = \psi(t, v, w)$ on a fixed polydisc $|t| < \delta_0$, $|v|, |w| < \varepsilon_0$. Assign $(v, w)$ the weights $(10, 6)$. In the equation $\gamma(t) \psi + h_1(t, \psi, v, w) = 0$, any monomial $u^a v^b w^c$ of $h_1$ satisfies $15a + 10b + 6c \ge 22$: if $a = 0$, its $(10,6)$-weight is at least $22$; if $a = 1$, then $10b + 6c \ge 7$ strictly increases weight; and if $a \ge 2$, then substituting $\psi$ of positive weight yields weight strictly above the minimum. Comparing lowest-weight terms therefore forces $\wt_{(10,6)}(\psi) \ge 22$.

Eliminating $u = \psi(t, v, w)$ from $u^2 + v^3 + w^5 = 0$ expresses $\pi^* B_t$ in the $(v, w)$-plane as the zero locus of
\[
  H(t, v, w) := v^3 + w^5 + h(t, v, w),
  \qquad h(t, v, w) := \psi(t, v, w)^2,
\]
where $h$ is holomorphic on $\{|t| < \delta_0, |v| < \varepsilon_0, |w| < \varepsilon_0\}$ and satisfies $\wt_{(10,6)}(h) \ge 44 > 30$. We claim that there exist $0 < \delta_1 \le \delta_0/2$ and $0 < \varepsilon_1 \le \varepsilon_0/2$ such that for all $|t| < \delta_1$, the curve $H(t, v, w) = 0$ has no singular point in $0 < \max(|v|, |w|) < \varepsilon_1$. Suppose to the contrary that there exist sequences $t_n \to 0$ and $(v_n, w_n) \to (0, 0)$ with $(v_n, w_n) \neq (0, 0)$ such that
\[
  \frac{\partial H}{\partial v}(t_n, v_n, w_n)
  = \frac{\partial H}{\partial w}(t_n, v_n, w_n) = 0.
\]
Put $r_n := \max\bigl\{|v_n|^{1/10}, |w_n|^{1/6}\bigr\} > 0$ and write $v_n = r_n^{10} V_n$, $w_n = r_n^6 W_n$, so that $r_n \to 0$ and $\max\{|V_n|, |W_n|\} = 1$. Writing $h(t, v, w) = \sum_{10b + 6c \ge 44} a_{b,c}(t) v^b w^c$, the Cauchy estimates on $\{|t| \le \delta_0/2, |v| \le \varepsilon_0/2, |w| \le \varepsilon_0/2\}$ show that every term of $r_n^{-20} \partial_v h(t_n, v_n, w_n)$ and $r_n^{-24} \partial_w h(t_n, v_n, w_n)$ carries a factor $r_n^{10b + 6c - 30}$ with $10b + 6c - 30 \ge 14$. Dividing the two partial-derivative equations by $r_n^{20}$ and $r_n^{24}$ therefore gives
\[
  3 V_n^2 + O(r_n^{14}) = 0, \qquad 5 W_n^4 + O(r_n^{14}) = 0,
\]
implying $(V_n, W_n) \to (0, 0)$, which contradicts $\max\{|V_n|, |W_n|\} = 1$. Thus $\pi^* B_t \setminus \{0_p\}$ is smooth on a fixed neighbourhood of $0_p$ for all $|t| < \delta_1$, proving~(i); because $\pi$ is \'etale away from $0_p$, $B_t$ is smooth on $U_p \setminus \{p\}$ for a fixed neighbourhood $U_p$ of $p$.

\smallskip
\noindent\emph{Step 3: Global smoothness of $B \setminus \{p\}$ and integrality of $B$.}
On the central fibre $X_0$, the curve $B_0 = \{u = 0, v^3 + w^5 = 0\} \subset \PP(7, 64, 45, 27)$ avoids $r = [0:1:0:0]$ (since $u(r) \neq 0$). Every point of $B_0 \setminus \{p\}$ satisfies $v \neq 0$, and on the $v = 1$ chart we have $B_0 \setminus \{p\} = \{u = 0, 1 + w^5 = 0\}/\mu_{45} \cong \AF^1_x/\mu_9 \cong \AF^1$, which is smooth.

Choose fixed open neighbourhoods $U_p, U_q, U_r \subset \XX$ of $(p, 0), (q, 0), (r, 0)$ such that over $|t| < \delta_1$, $B_t$ is smooth on $(U_p \setminus \{p\}) \cup U_q$ and $B_t \cap U_r = \varnothing$. On the closed subset $K := \XX \setminus (U_p \cup U_q \cup U_r)$ (restricted over $|t| < \delta_1$), $f$ is smooth and $\omega_{\XX/\DD}^{[-8]}$ is a line bundle; in local fibre coordinates $(y_1, y_2)$ with $s_8$ represented by $g(t, y_1, y_2)$, the relative singular locus $Z := \{g = \partial_{y_1} g = \partial_{y_2} g = 0\} \cap K$ is closed in $\XX$ and disjoint from $X_0$ because $B_0 \setminus \{p\}$ is smooth. By properness of $f$, $f(Z)$ is closed in $\DD$ and avoids $0$; shrinking $\DD$ gives $Z = \varnothing$, so $B_t \setminus \{p\}$ is smooth.

To show that $B = B_t$ is integral, suppose $\Gamma$ is an irreducible component of $B$ not passing through $q$. Since $\Sing(X) = \{p, q\}$ and $\ind_p(K_X) = 7$, the divisor $7L$ is Cartier in a neighbourhood of $\Gamma$, so $(7L \cdot \Gamma) \in \ZZ_{\ge 1}$ by ampleness of $L$. On the other hand,
\[
  1 \le (7L \cdot \Gamma) \le (7L \cdot B) = 56 L^2 = \frac{56}{63} = \frac{8}{9},
\]
a contradiction. Hence every irreducible component of $B$ passes through $q$. Because $\rho^* B$ is smooth (in particular reduced and analytically irreducible) at $0_q$, $B$ cannot have more than one component through $q$ nor multiplicity greater than~$1$ along its unique component. Therefore $B$ is integral, proving~(iii).

Finally, since $\Sing(X) = \{p, q\} \subset B$, the complement $X \setminus B$ is smooth, giving~(iv).
\end{proof}

\begin{proposition}
\label{prop:projection}
The sections $s_7, s_8, s_9$ define a finite morphism
\[
  \phi = [s_7 : s_8 : s_9] \colon X \longrightarrow \PP(7, 8, 9).
\]
Moreover, its restriction to $X \setminus B$ composes to a finite morphism
\[
  \psi = \left(\frac{s_7^8}{s_8^7},\; \frac{s_9^8}{s_8^9}\right) \colon X \setminus B \longrightarrow \AF^2.
\]
\end{proposition}

\begin{proof}
The graded $\CC$-algebra homomorphism $\CC[z_7, z_8, z_9] \to \bigoplus_{m \ge 0} H^0(X, \omega_X^{[-m]})$ sending $z_k \mapsto s_k|_X$ ($k = 7, 8, 9$) induces a morphism $\phi \colon X \to \PP(7, 8, 9)$ on the union of the nonvanishing loci of $s_7, s_8, s_9$, which covers $X$ by Lemma~\ref{lem:sections}. Since $504 = \operatorname{lcm}(7, 8, 9)$ is divisible by all weights of $\PP(7, 8, 9)$ and by the local Cartier indices $7, 9$ of $L$ on $X$, both $\OO_{\PP(7,8,9)}(504)$ and $\OO_X(504L)$ are ample line bundles satisfying
\[
  \phi^* \OO_{\PP(7,8,9)}(504) \cong \OO_X(504L).
\]
Thus $\phi$ contracts no curve; as $X$ and $\PP(7,8,9)$ are projective, $\phi$ is finite.

The open chart $\{z_8 \neq 0\} \subset \PP(7, 8, 9)$ is isomorphic to $\AF^2 / \mu_8(7, 1)$, and its preimage under $\phi$ is $\{s_8|_X \neq 0\} = X \setminus B$. Hence $\phi|_{X \setminus B} \colon X \setminus B \to \AF^2/\mu_8(7,1)$ is finite. The morphism
\[
  \varphi \colon \AF^2 / \mu_8(7, 1) \longrightarrow \AF^2,
  \qquad [a, b] \longmapsto (a^8, b^8),
\]
is well-defined and finite, because $\CC[a, b]$ is finite over $\CC[a^8, b^8]$ and therefore so is the invariant subring $\CC[a, b]^{\mu_8}$. Normalizing $[z_7 : z_8 : z_9]$ by $\lambda^8 z_8 = 1$ gives $a = \lambda^7 z_7$ and $b = \lambda^9 z_9$, whence
\[
  (a^8, b^8) = (\lambda^{56} z_7^8, \lambda^{72} z_9^8) = \left(\frac{z_7^8}{z_8^7},\; \frac{z_9^8}{z_8^9}\right).
\]
Thus $\psi = \varphi \circ \phi|_{X \setminus B}$ is finite as a composition of finite morphisms.
\end{proof}

\begin{proposition}
\label{prop:base-locus}
Let $V_{72} := \langle s_8^9, s_9^8, s_7^8 s_8^2 \rangle \subset H^0(X, \OO_X(72L))$. For any $z \in X \setminus B$, let $V_{72, z} \subset V_{72}$ be the subspace of sections vanishing at $z$. Then $\Bs(V_{72, z}) \cap (X \setminus B)$ is finite.
\end{proposition}

\begin{proof}
On the smooth open set $X \setminus B$, $\OO_X(72L)$ is a line bundle and $s_8$ is nowhere vanishing. Putting $h_1 := s_9^8 / s_8^9$ and $h_2 := s_7^8 / s_8^7$ (the coordinates of $\psi$ in reverse order), dividing elements of $V_{72}$ by $s_8^9$ identifies $V_{72}$ with $\{c_0 + c_1 h_1 + c_2 h_2 : c_0, c_1, c_2 \in \CC\}$. Since $\psi \colon X \setminus B \to \AF^2$ is a finite morphism from an irreducible surface to $\AF^2$, it is surjective, so $1, h_1, h_2$ are linearly independent over $\CC$ and $V_{72, z}$ has dimension~$2$. A point $y \in X \setminus B$ lies in $\Bs(V_{72, z})$ if and only if $h_1(y) = h_1(z)$ and $h_2(y) = h_2(z)$, i.e., $y \in \psi^{-1}(\psi(z))$, which is finite by Proposition~\ref{prop:projection}.
\end{proof}

\begin{corollary}
\label{coro:Cz}
Let $D$ be an effective $\QQ$-divisor on $X$ with $B \not\subset \Supp D$, and let $z \in X \setminus B$. Then there exists a divisor $C_z \in |V_{72, z}| \subset |72L|$ passing through $z$ that shares no irreducible component with $D$.
\end{corollary}

\begin{proof}
Since $B \not\subset \Supp D$, every irreducible component $D_i$ of $D$ intersects $X \setminus B$ in a curve (infinite set), and therefore cannot be contained in the finite set $\Bs(V_{72, z}) \cap (X \setminus B)$ of Proposition~\ref{prop:base-locus}. Thus the sections in $V_{72, z}$ vanishing along $D_i$ form a proper linear subspace of $V_{72, z}$. Choosing a nonzero section in $V_{72, z}$ outside the finite union of these proper subspaces gives the desired divisor $C_z \in |V_{72, z}|$.
\end{proof}

\section{The weighted extraction at \texorpdfstring{$p$}{p}}
\label{sec:extraction}

\begin{proposition}
\label{prop:compute}
There exists a projective algebraic birational morphism $\sigma \colon Y \to X$, isomorphic away from $p$, whose local analytic model at $p$ is the $\mu_7$-quotient of the $(15, 10, 6)$-weighted blow-up $\widetilde{\sigma} \colon \widetilde{Y} \to \widetilde{X}_p$ of the $E_8$ index-one cover at $p$:
\[
\begin{tikzcd}
  (\widetilde{E} \subset \widetilde{Y}) \arrow[d, "\widetilde{\sigma}"'] \arrow[r, "\pi'"] & (E \subset Y) \arrow[d, "\sigma"] \\
  (0_p \in \widetilde{X}_p) \arrow[r, "\pi"'] & (p \in X)
\end{tikzcd}
\]
Its exceptional locus is a single prime divisor $E \cong \PP^1$. The pair $(Y, E)$ is plt, $-E$ is $\sigma$-ample, and
\begin{equation}
\label{eq:extraction-data}
  A_X(E) = \frac{1}{7}, \qquad E^2 = -\frac{7}{30}, \qquad \ord_E(B) = \frac{15}{7}.
\end{equation}
Moreover, the different $\Delta_E := \Diff_E(0)$ is supported at three distinct points $P_2, P_3, P_5 \in E$ with
\begin{equation}
\label{eq:different}
  (E, \Delta_E) = \left(\PP^1,\; \frac{1}{2} P_2 + \frac{2}{3} P_3 + \frac{4}{5} P_5\right),
  \qquad \alpha(E, \Delta_E) = 6 > 1.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: Projective algebraic construction.}
On $\widetilde{X}_p = \{u^2 + v^3 + w^5 = 0\}$, the three monomials $u^{14}, v^{21}, w^{35}$ all have $(15, 10, 6)$-weight $210$ and $\mu_7$-weight $0 \pmod{7}$. They therefore lie in the completed invariant local ring $\widehat{\OO}_{X, p} = \widehat{\OO}_{\widetilde{X}_p, 0}^{\mu_7}$ and generate an $\mathfrak{m}_p$-primary ideal $\widehat{\mathcal{I}}_p = (u^{14}, v^{21}, w^{35}) \subset \widehat{\OO}_{X, p}$. Because any $\mathfrak{m}_p$-primary ideal contains a power of $\mathfrak{m}_p$, $\widehat{\mathcal{I}}_p$ descends uniquely to an algebraic ideal sheaf $\mathcal{I} \subset \OO_X$ cosupported at $p$. Let $\sigma \colon Y \to X$ be the normalized blow-up of $\mathcal{I}$. Then $\sigma$ is a projective algebraic birational morphism, isomorphic away from $p$, with $\mathcal{I} \cdot \OO_Y$ an invertible $\sigma$-ample ideal sheaf.

We verify that locally near $p$, $Y$ coincides with $\widetilde{Y}/\mu_7$, where $\widetilde{\sigma} \colon \widetilde{Y} \to \widetilde{X}_p$ is the $(15, 10, 6)$-weighted blow-up. On the $(w)$-chart of $\widetilde{Y}$, introduce orbifold coordinates $(t, a, b)$ by
\[
  w = t^6, \qquad u = t^{15} a, \qquad v = t^{10} b,
\]
modulo the $\mu_6$-action $\epsilon \cdot (t, a, b) = (\epsilon t, \epsilon^{-15} a, \epsilon^{-10} b) = (\epsilon t, \epsilon^3 a, \epsilon^2 b)$ ($\epsilon^6 = 1$). Substituting into $u^2 + v^3 + w^5 = 0$ yields $t^{30}(a^2 + b^3 + 1) = 0$, so the strict transform is $a^2 + b^3 + 1 = 0$ and the exceptional curve $\widetilde{E}$ is given by $t = 0$. On the blow-up chart of $\mathcal{I}$ where $w^{35}$ generates $\mathcal{I}$, the ratios $u^{14}/w^{35} = a^{14}$ and $v^{21}/w^{35} = b^{21}$ make $t, a, b$ integral over $\OO_{X,p}[a^{14}, b^{21}]$, so its normalization in $K(X)$ is precisely $(\CC\{t, a, b\}^{\mu_6}/(a^2 + b^3 + 1))^{\mu_7}$, i.e., the $\mu_7$-quotient of the $(w)$-chart of $\widetilde{Y}$. The $(u)$- and $(v)$-charts match identically, proving that $Y_{\mathrm{loc}} \cong \widetilde{Y}/\mu_7$ and that its exceptional locus is the single prime divisor $E = \widetilde{E}/\mu_7$, with $-E$ $\sigma$-ample.

\smallskip
\noindent\emph{Step 2: Geometry of $(\widetilde{Y}, \widetilde{E})$.}
The exceptional curve $\widetilde{E} = \{u^2 + v^3 + w^5 = 0\} \subset \PP(15, 10, 6)$ maps onto the line $\{U + V + W = 0\} \subset \PP^2$ via $[u:v:w] \mapsto [u^2 : v^3 : w^5]$. Because $\gcd(2, 3, 5) = 1$, the Chinese remainder theorem ensures that this map is an isomorphism $\PP(15, 10, 6) \xrightarrow{\sim} \PP^2$, so $\widetilde{E} \cong \PP^1$.

We compute the singularities of $\widetilde{Y}$ along $\widetilde{E}$ and the different $\Delta_{\widetilde{E}} := \Diff_{\widetilde{E}}(0)$ on $\widetilde{Y}$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Away from $\{u v w = 0\}$:} On the $(w)$-chart, a point $(0, a, b)$ with $a b \neq 0$ has stabilizer $\{\epsilon \in \mu_6 : \epsilon^3 = \epsilon^2 = 1\} = \{1\}$, so $\widetilde{Y}$ is smooth along $\widetilde{E} \setminus \{\widetilde{P}_2, \widetilde{P}_3, \widetilde{P}_5\}$, where $\widetilde{P}_2 := \widetilde{E} \cap \{u = 0\}$, $\widetilde{P}_3 := \widetilde{E} \cap \{v = 0\}$, and $\widetilde{P}_5 := \widetilde{E} \cap \{w = 0\}$.
  \item \emph{At $\widetilde{P}_2$ ($a = 0$ on the $(w)$-chart):} On $\widetilde{E}$, $b^3 + 1 = 0$; its three roots are identified by $\mu_6$. Choose $\beta$ with $\beta^3 = -1$ and represent $\widetilde{P}_2$ by $(0, 0, \beta)$. Since $\frac{\partial}{\partial b}(a^2 + b^3 + 1)|_{(0,0,\beta)} = 3\beta^2 \neq 0$, $(t, a)$ are smooth local coordinates on the covering chart, with $a$ a local parameter along $\widetilde{E} = \{t = 0\}$. The stabilizer in $\mu_6$ fixing $(0, 0, \beta)$ is $\{\epsilon \in \mu_6 : \epsilon^2 = 1\} = \mu_2$, acting by $(t, a) \mapsto (-t, -a)$. Thus $\widetilde{Y}$ has an $A_1 = \frac{1}{2}(1, 1)$ singularity at $\widetilde{P}_2$, the induced cover on $\widetilde{E}$ is $a \mapsto a^2$ of ramification index~$2$, and $\operatorname{coeff}_{\widetilde{P}_2}(\Delta_{\widetilde{E}}) = 1 - \frac{1}{2} = \frac{1}{2}$.
  \item \emph{At $\widetilde{P}_3$ ($b = 0$ on the $(w)$-chart):} Representing $\widetilde{P}_3$ by $(0, i, 0)$, we have $\frac{\partial}{\partial a}(a^2 + b^3 + 1)|_{(0,i,0)} = 2i \neq 0$, so $(t, b)$ are local coordinates with $b$ along $\widetilde{E}$. The stabilizer in $\mu_6$ is $\{\epsilon \in \mu_6 : \epsilon^3 = 1\} = \mu_3$, acting by $(t, b) \mapsto (\omega_3 t, \omega_3^2 b)$ ($\omega_3 = e^{2\pi i/3}$). Thus $\widetilde{Y}$ has an $A_2 = \frac{1}{3}(1, 2)$ singularity at $\widetilde{P}_3$ and $\operatorname{coeff}_{\widetilde{P}_3}(\Delta_{\widetilde{E}}) = 1 - \frac{1}{3} = \frac{2}{3}$.
  \item \emph{At $\widetilde{P}_5$ ($w = 0$):} On the $(v)$-chart $v = s^{10}$, $u = s^{15} c$, $w = s^6 d$ modulo $\mu_{10}$ acting by $\eta \cdot (s, c, d) = (\eta s, \eta^5 c, \eta^4 d)$, the strict transform is $c^2 + 1 + d^5 = 0$ and $\widetilde{E} = \{s = 0\}$. Representing $\widetilde{P}_5$ by $(0, i, 0)$, $(s, d)$ are local coordinates with $d$ along $\widetilde{E}$, and the stabilizer in $\mu_{10}$ is $\mu_5$ acting by $(s, d) \mapsto (\omega_5 s, \omega_5^4 d)$ ($\omega_5 = e^{2\pi i/5}$). Thus $\widetilde{Y}$ has an $A_4 = \frac{1}{5}(1, 4)$ singularity at $\widetilde{P}_5$ and $\operatorname{coeff}_{\widetilde{P}_5}(\Delta_{\widetilde{E}}) = 1 - \frac{1}{5} = \frac{4}{5}$.
\end{itemize}
Therefore $(\widetilde{E}, \Delta_{\widetilde{E}}) = \bigl(\PP^1, \frac{1}{2}\widetilde{P}_2 + \frac{2}{3}\widetilde{P}_3 + \frac{4}{5}\widetilde{P}_5\bigr)$, which is klt, so $(\widetilde{Y}, \widetilde{E})$ is plt near $\widetilde{E}$ by~\cite[Theorem~4.9]{Kol13}.

Pulling back the canonical form $\eta_p = \Res \frac{du \wedge dv \wedge dw}{u^2 + v^3 + w^5}$ on the $(w)$-chart gives $du \wedge dv \wedge dw = 6 t^{30}\, da \wedge db \wedge dt$ and $u^2 + v^3 + w^5 = t^{30}(a^2 + b^3 + 1)$, so $t^{30}$ cancels completely:
\[
  \widetilde{\sigma}^* \eta_p = \Res_{a^2 + b^3 + 1 = 0} \frac{6\, da \wedge db \wedge dt}{a^2 + b^3 + 1}.
\]
Hence $\ord_{\widetilde{E}}(K_{\widetilde{Y}} - \widetilde{\sigma}^* K_{\widetilde{X}_p}) = 0$, giving $A_{\widetilde{X}_p}(\widetilde{E}) = 1$. By adjunction $K_{\widetilde{Y}} + \widetilde{E} = \widetilde{\sigma}^* K_{\widetilde{X}_p} + \widetilde{E}$, restricting to $\widetilde{E}$ yields
\[
  \widetilde{E}^2 = \deg(K_{\widetilde{E}} + \Delta_{\widetilde{E}}) = -2 + \frac{1}{2} + \frac{2}{3} + \frac{4}{5} = -\frac{1}{30}.
\]

\smallskip
\noindent\emph{Step 3: Descent to $(Y, E)$ and invariants.}
On the $(w)$-chart, the $\mu_7(1,3,6)$-action on $(u, v, w)$ lifts to $(t, a, b)$ by
\[
  \zeta \cdot (t, a, b) = (\zeta t, a, b),
\]
since $(\zeta t)^6 = \zeta^6 w$, $(\zeta t)^{15} a = \zeta u$, and $(\zeta t)^{10} b = \zeta^3 v$; identically, on the $(v)$-chart $\mu_7$ acts by $\zeta \cdot (s, c, d) = (\zeta s, c, d)$. Consequently, $\mu_7$ fixes $\widetilde{E}$ pointwise and acts faithfully of order~$7$ in the normal direction $t$ (resp.~$s$). Thus:
\begin{itemize}[leftmargin=1.8em]
  \item $\pi'|_{\widetilde{E}} \colon \widetilde{E} \xrightarrow{\sim} E$ is an isomorphism (in particular $E \cong \PP^1$, and we denote by $P_2, P_3, P_5$ the images of $\widetilde{P}_2, \widetilde{P}_3, \widetilde{P}_5$);
  \item $\pi' \colon \widetilde{Y} \to Y$ has degree $7$, ramification index $e = 7$ along $\widetilde{E}$, and is \'etale in codimension one away from $\widetilde{E}$.
\end{itemize}
(Note that quotienting by the pseudo-reflection $t \mapsto \zeta t$ replaces the normal parameter $t$ by $T = t^7$, so $Y$ acquires cyclic quotient singularities $\frac{1}{2}(1,1)$, $\frac{1}{3}(1,2)$, and $\frac{1}{5}(7,4) \cong \frac{1}{5}(1,2)$ at $P_2, P_3, P_5$, respectively.)

From $(\pi')^* E = 7 \widetilde{E}$ and Riemann--Hurwitz $K_{\widetilde{Y}} = (\pi')^* K_Y + 6 \widetilde{E}$, we obtain
\[
  K_{\widetilde{Y}} + \widetilde{E} = (\pi')^*(K_Y + E).
\]
By~\cite[Proposition~5.20]{KM98}, $(Y, E)$ is plt near $E$ because $(\widetilde{Y}, \widetilde{E})$ is plt; since $Y \setminus E \cong X \setminus \{p\}$ is klt, $(Y, E)$ is plt everywhere on $Y$. Restricting $K_{\widetilde{Y}} + \widetilde{E} = (\pi')^*(K_Y + E)$ along the isomorphism $\pi'|_{\widetilde{E}} \colon \widetilde{E} \xrightarrow{\sim} E$ gives $(E, \Delta_E) = \bigl(\PP^1, \frac{1}{2} P_2 + \frac{2}{3} P_3 + \frac{4}{5} P_5\bigr)$. Since $\deg(-(K_E + \Delta_E)) = 2 - \bigl(\frac{1}{2} + \frac{2}{3} + \frac{4}{5}\bigr) = \frac{1}{30}$ and every effective $\QQ$-divisor $D_E \qsim -(K_E + \Delta_E)$ on $\PP^1$ has multiplicity at most $1/30$ at each point, we obtain
\[
  \alpha(E, \Delta_E) = \frac{1 - 4/5}{1/30} = 6 > 1
\]
(cf.~\cite[Lemma~6.4]{CR15}).

Finally, Lemma~\ref{lem:finite-cover}(i) gives $A_X(E) = \frac{1}{7} A_{\widetilde{X}_p}(\widetilde{E}) = \frac{1}{7}$. By the projection formula,
\[
  7 E^2 = \deg(\pi') E^2 = \bigl((\pi')^* E\bigr)^2 = (7 \widetilde{E})^2 = 49 \widetilde{E}^2,
\]
whence $E^2 = 7 \widetilde{E}^2 = -\frac{7}{30}$ (confirming $(-E) \cdot E = \frac{7}{30} > 0$). By Proposition~\ref{prop:curve}(i), $\pi^* s_8 = (\gamma(t) u + h_1) \eta_p^{-8}$ with $\gamma(t) \neq 0$ and $\wt_{(15,10,6)}(h_1) \ge 22 > 15$, so $\ord_{\widetilde{E}}(\pi^* B) = 15$; applying Lemma~\ref{lem:finite-cover}(i) once more yields $\ord_E(B) = \frac{1}{7}\ord_{\widetilde{E}}(\pi^* B) = \frac{15}{7}$.
\end{proof}

\section{The alpha invariant}
\label{sec:alpha}

We first establish local log canonical threshold bounds for anticanonical $\QQ$-divisors not containing $B$.

\begin{proposition}
\label{prop:B-free}
Let $D \qsim L$ be an effective $\QQ$-divisor on $X$ with $B \not\subset \Supp D$. Then
\[
  \lct_p(X, D) \ge \frac{9}{16},
  \qquad
  \lct_z(X, D) \ge \frac{7}{8} \quad \text{for all } z \in X \setminus \{p\}.
\]
\end{proposition}

\begin{proof}
\emph{At $p$.}
Write $\sigma^* D = D^\# + d E$ with $d := \ord_E(D) \ge 0$. If $d = 0$, then $\lct_p(X, D) = +\infty$. Assume $d > 0$. Since $B \not\subset \Supp D$, the strict transforms $D^\#$ and $B^\# = \sigma^* B - \ord_E(B) E$ are effective $\QQ$-Cartier divisors sharing no common component, so $(D^\# \cdot B^\#) \ge 0$. Using $(\sigma^* D \cdot E) = (\sigma^* B \cdot E) = 0$ and~\eqref{eq:extraction-data}, we obtain
\begin{align*}
  \frac{8}{63} = (D \cdot B)
  &= (\sigma^* D \cdot \sigma^* B)
   = (D^\# \cdot B^\#) - d \ord_E(B) E^2 \\
  &\ge -d \cdot \frac{15}{7} \cdot \left(-\frac{7}{30}\right) = \frac{d}{2}.
\end{align*}
Thus $d \le 16/63$. By Proposition~\ref{prop:compute}, the extraction $\sigma \colon (Y, E) \to (X, p)$ satisfies all hypotheses of Lemma~\ref{lem:local}, so Lemma~\ref{lem:local}(i) yields
\[
  \lct_p(X, D) = \frac{A_X(E)}{d} = \frac{1/7}{d} \ge \frac{9}{16}.
\]

\smallskip
\noindent\emph{At $q$.}
Let $\rho \colon (\CC^2, 0_q) \to (X, q)$ be the local quasi-\'etale quotient cover of degree~$9$, with $\rho^{-1}(q) = \{0_q\}$. Because $\rho^* B$ is smooth at $0_q$ (Proposition~\ref{prop:curve}(ii)) and shares no component with $\rho^* D$, we have
\[
  \mult_{0_q}(\rho^* D) \le (\rho^* D \cdot \rho^* B)_{0_q} = 9(D \cdot B)_q \le 9(D \cdot B) = \frac{8}{7}.
\]
By Lemma~\ref{lem:finite-cover}(ii) and Lemma~\ref{lem:mult}, $\lct_q(X, D) = \lct_{0_q}(\CC^2, \rho^* D) \ge 7/8$.

\smallskip
\noindent\emph{At $z \in B \setminus \{p, q\}$.}
Both $X$ and $B$ are smooth at $z$ by Proposition~\ref{prop:curve}(iii) and Corollary~\ref{cor:general-fibre}. Hence
\[
  \mult_z(D) \le (D \cdot B)_z \le (D \cdot B) = \frac{8}{63},
\]
and Lemma~\ref{lem:mult} gives $\lct_z(X, D) \ge 63/8 > 7/8$.

\smallskip
\noindent\emph{At $z \in X \setminus B$.}
By Corollary~\ref{coro:Cz}, there exists a divisor $C_z \in |72L|$ passing through $z$ that shares no component with $D$. Since $X$ is smooth at $z$ (Proposition~\ref{prop:curve}(iv)),
\[
  \mult_z(D) \le (D \cdot C_z)_z \le (D \cdot C_z) = 72 L^2 = \frac{8}{7},
\]
and Lemma~\ref{lem:mult} yields $\lct_z(X, D) \ge 7/8$.
\end{proof}

\begin{proposition}
\label{prop:alpha}
The surface $X$ satisfies $\alpha(X) = \frac{8}{15}$, and $B/8$ is the unique effective $\QQ$-divisor $D \qsim L$ attaining $\lct(X, D) = \frac{8}{15}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:compute} and Lemma~\ref{lem:local}(i),
\[
  \lct_p(X, B/8) = 8 \lct_p(X, B) = 8 \cdot \frac{1/7}{15/7} = \frac{8}{15}.
\]
At $q$, $\rho^* B$ is smooth at $0_q$, so $\lct_q(X, B) = \lct_{0_q}(\CC^2, \rho^* B) = 1$ by Lemma~\ref{lem:finite-cover}(ii); at every $z \in B \setminus \{p, q\}$, both $X$ and $B$ are smooth, so $\lct_z(X, B) = 1$. Thus
\begin{equation}
\label{eq:lct-B-away}
  \lct_z(X, B/8) =
  \begin{cases}
    8, & z \in B \setminus \{p\}, \\
    +\infty, & z \in X \setminus B.
  \end{cases}
\end{equation}
In particular,
\begin{equation}
\label{eq:upper}
  \lct(X, B/8) = \frac{8}{15}.
\end{equation}

Now let $D \qsim L$ be any effective $\QQ$-divisor on $X$, and write $D = k B + D_0$ with $k \ge 0$ and $B \not\subset \Supp D_0$. Intersecting with the ample divisor $L$ gives $(1 - 8k) L^2 = (D_0 \cdot L) \ge 0$, hence $0 \le k \le 1/8$. If $k = 1/8$, then $(D_0 \cdot L) = 0$ forces $D_0 = 0$, so $D = B/8$. Assume now that $k < 1/8$, and set $t := 8k \in [0, 1)$ and $D' := \frac{1}{1 - t} D_0$. Then $D' \qsim L$ is effective with $B \not\subset \Supp D'$, and
\begin{equation}
\label{eq:convex-decomposition}
  D = t \frac{B}{8} + (1 - t) D', \qquad 0 \le t < 1.
\end{equation}
For every prime divisor $F$ over $X$, Proposition~\ref{prop:B-free} and~\eqref{eq:upper} give
\[
  \frac{A_X(F)}{\ord_F(D')} \ge \frac{9}{16},
  \qquad
  \frac{A_X(F)}{\ord_F(B/8)} \ge \frac{8}{15},
\]
and therefore
\begin{equation}
\label{eq:low}
  \ord_F(D) = t \ord_F(B/8) + (1 - t)\ord_F(D')
  \le A_X(F)\!\left(\frac{15}{8} t + \frac{16}{9}(1 - t)\right)
  = A_X(F)\frac{128 + 7t}{72}.
\end{equation}
Taking the infimum of $A_X(F)/\ord_F(D)$ over all $F$ yields
\[
  \lct(X, D) \ge \frac{72}{128 + 7t} > \frac{72}{135} = \frac{8}{15}
\]
for $0 \le t < 1$. Combining this strict inequality with~\eqref{eq:upper} proves both assertions.
\end{proof}

\section{The stability threshold and proof of Theorem~\ref{thm:main}}
\label{sec:delta}

On the extraction $\sigma \colon (Y, E) \to (X, p)$ of Proposition~\ref{prop:compute}, set $M := \sigma^* L$ and let $B^\# \subset Y$ denote the strict transform of $B$. Since $B \qsim 8L$ and $\ord_E(B) = 15/7$, we have $B^\# \qsim 8M - \frac{15}{7} E$, and the intersection numbers on $Y$ are
\begin{equation}
\label{eq:intersection-data}
\begin{gathered}
  M^2 = \frac{1}{63}, \qquad (M \cdot E) = 0, \qquad E^2 = -\frac{7}{30}, \\
  (E \cdot B^\#) = -\frac{15}{7} E^2 = \frac{1}{2},
  \qquad
  (B^\#)^2 = 64 M^2 + \left(\frac{15}{7}\right)^2 E^2 = -\frac{1}{18}.
\end{gathered}
\end{equation}

\begin{proposition}
\label{prop:volume}
For $0 \le t \le \frac{15}{56}$, the $\QQ$-Cartier divisor $M - tE$ on $Y$ admits the Zariski decomposition $M - tE = P(t) + N(t)$ with positive and negative parts
\begin{equation}
\label{eq:PN}
\begin{aligned}
  P(t) &= M - tE, &
  N(t) &= 0, &&
  0 \le t \le \frac{16}{63}, \\[4pt]
  P(t) &\qsim 72\!\left(\frac{15}{56} - t\right)\!\left(M - \frac{16}{63} E\right), &
  N(t) &= \left(9t - \frac{16}{7}\right) B^\#, &&
  \frac{16}{63} \le t \le \frac{15}{56}.
\end{aligned}
\end{equation}
For $t > \frac{15}{56}$, the divisor $M - tE$ is not pseudo-effective. Consequently,
\begin{equation}
\label{eq:volume}
  \vol(M - tE) =
  \begin{cases}
    \displaystyle \frac{1}{63} - \frac{7}{30} t^2, & \displaystyle 0 \le t \le \frac{16}{63}, \\[8pt]
    \displaystyle \frac{(56t - 15)^2}{735}, & \displaystyle \frac{16}{63} \le t \le \frac{15}{56}, \\[8pt]
    0, & \displaystyle t \ge \frac{15}{56}.
  \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Let $\mu \colon \widehat{Y} \to Y$ be a smooth resolution of the four cyclic quotient singularities of $Y$ ($q, P_2, P_3, P_5$). Because $\vol(M - tE) = \vol(\mu^*(M - tE))$, we verify~\eqref{eq:PN} by checking that $\mu^* P(t) + \mu^* N(t)$ satisfies the defining properties of the Zariski decomposition on the smooth projective surface $\widehat{Y}$~\cite[Theorem~2.3.19]{Laz04}.

\smallskip
\noindent\emph{Range $0 \le t \le 16/63$.}
By~\eqref{eq:intersection-data}, we have
\[
  ((M - tE) \cdot E) = \frac{7t}{30} \ge 0,
  \qquad
  ((M - tE) \cdot B^\#) = \frac{8}{63} - \frac{t}{2} \ge 0.
\]
From $B^\# \qsim 8M - \frac{15}{7} E$, we rewrite $E \qsim \frac{56}{15} M - \frac{7}{15} B^\#$, which yields
\[
  M - tE \qsim \left(1 - \frac{56t}{15}\right) M + \frac{7t}{15} B^\#.
\]
For any irreducible curve $\Gamma \subset Y$ distinct from $E$ and $B^\#$, we have $(M \cdot \Gamma) \ge 0$ (as $M = \sigma^* L$ is nef) and $(B^\# \cdot \Gamma) \ge 0$; since $t \le 16/63 < 15/56$, it follows that
\[
  ((M - tE) \cdot \Gamma) \ge \left(1 - \frac{56t}{15}\right)(M \cdot \Gamma) \ge 0.
\]
Hence $M - tE$ is nef on $Y$, so $\mu^*(M - tE)$ is nef on $\widehat{Y}$, giving $P(t) = M - tE$, $N(t) = 0$, and $\vol(M - tE) = (M - tE)^2 = \frac{1}{63} - \frac{7}{30} t^2$.

\smallskip
\noindent\emph{Range $16/63 \le t \le 15/56$.}
Set $h(t) := 9t - \frac{16}{7} \ge 0$, $N(t) := h(t) B^\#$, and $P(t) := M - tE - h(t) B^\#$. Substituting $B^\# \qsim 8M - \frac{15}{7} E$ gives
\begin{align*}
  P(t) &\qsim \bigl(1 - 8 h(t)\bigr) M + \left(\frac{15}{7} h(t) - t\right) E \\
       &= \left(\frac{135}{7} - 72t\right) M - \frac{16}{63}\left(\frac{135}{7} - 72t\right) E
        = 72\!\left(\frac{15}{56} - t\right)\!\left(M - \frac{16}{63} E\right).
\end{align*}
Since $M - \frac{16}{63} E$ is nef by the previous paragraph and $72(\frac{15}{56} - t) \ge 0$, the divisor $P(t)$ is nef on $Y$ (hence $\mu^* P(t)$ is nef on $\widehat{Y}$), and $N(t)$ is effective (hence $\mu^* N(t)$ is effective). Moreover, by~\eqref{eq:intersection-data},
\[
  (P(t) \cdot B^\#) = \left(\frac{8}{63} - \frac{t}{2}\right) - \left(9t - \frac{16}{7}\right)\!\left(-\frac{1}{18}\right) = 0,
\]
so $\mu^* P(t)$ has intersection zero with every irreducible component of $\Supp(\mu^* B^\#)$ (both the strict transform of $B^\#$ and the $\mu$-exceptional curves over $B^\# \cap \Sing(Y)$). The span of the components of $\Supp(\mu^* B^\#)$ splits orthogonally as $\RR[\mu^* B^\#] \oplus V_{\mathrm{exc}}$, where $V_{\mathrm{exc}}$ is spanned by those $\mu$-exceptional curves. Since $V_{\mathrm{exc}}$ is negative definite by Grauert's criterion and $(\mu^* B^\#)^2 = (B^\#)^2 = -1/18 < 0$, the intersection matrix of $\Supp(\mu^* B^\#)$ is negative definite. By uniqueness of Zariski decomposition on $\widehat{Y}$~\cite[Theorem~2.3.19]{Laz04}, $\mu^*(M - tE) = \mu^* P(t) + \mu^* N(t)$ is the Zariski decomposition. Since
\[
  \left(M - \frac{16}{63} E\right)^2
  = \frac{1}{63} - \frac{7}{30}\left(\frac{16}{63}\right)^2 = \frac{1}{1215},
\]
we obtain
\[
  \vol(M - tE) = P(t)^2 = \frac{72^2}{1215}\left(\frac{15}{56} - t\right)^2 = \frac{(56t - 15)^2}{735}.
\]

\smallskip
\noindent\emph{Range $t > 15/56$.}
Set $Q := M - \frac{16}{63} E$, which is nef on $Y$ with $(Q \cdot B^\#) = 0$ and $(Q \cdot E) = \frac{16}{63} \cdot \frac{7}{30} = \frac{8}{135} > 0$. Since $M - tE \qsim \frac{1}{8} B^\# - \bigl(t - \frac{15}{56}\bigr) E$, we have
\[
  ((M - tE) \cdot Q) = -\frac{8}{135}\left(t - \frac{15}{56}\right) < 0,
\]
so $M - tE$ is not pseudo-effective and $\vol(M - tE) = 0$.
\end{proof}

\begin{proposition}
\label{prop:delta}
The exceptional divisor $E$ satisfies
\[
  T_X(E) = \frac{15}{56},
  \qquad
  S_X(E) = \frac{263}{1512},
  \qquad
  \delta_X(E) = \frac{A_X(E)}{S_X(E)} = \frac{216}{263}.
\]
Moreover, $\delta(X) = \delta_X(E) = \frac{216}{263} < 1$, and $X$ is K-unstable.
\end{proposition}

\begin{proof}
That $T_X(E) = 15/56$ follows immediately from Proposition~\ref{prop:volume}. Since $L^2 = 1/63$, integrating~\eqref{eq:volume} yields
\begin{align*}
  S_X(E)
  &= 63 \left[ \int_0^{16/63} \left(\frac{1}{63} - \frac{7}{30} t^2\right) dt
     + \int_{16/63}^{15/56} \frac{(56t - 15)^2}{735}\,dt \right] \\
  &= \left(\frac{16}{63} - \frac{2048}{25515}\right) + \frac{7}{29160}
   = \frac{4432}{25515} + \frac{7}{29160}
   = \frac{263}{1512}.
\end{align*}
Hence $\delta_X(E) = \frac{1/7}{263/1512} = \frac{216}{263} < 1$. By Proposition~\ref{prop:compute}, the plt extraction $\sigma \colon (Y, E) \to (X, p)$ satisfies the hypotheses of Lemma~\ref{lem:local}, so
\[
  \delta_p(X) = \delta_X(E) = \frac{216}{263} < 1,
\]
and therefore $\delta(X) = \delta_p(X) = \frac{216}{263} < 1$ by Lemma~\ref{lem:local}(ii). In particular, $X$ is K-unstable by~\eqref{eq:delta-criterion}.
\end{proof}

\begin{table}[ht]
\centering
\caption{Singular points of $X_0$ and key local invariants on $X_0$ and $X$ (where $D' \qsim -K_X$ denotes any effective $B$-free $\QQ$-divisor).}
\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Point & Analytic type & Index & On $X$ & Local invariants \\
\midrule
$p = [1:0:0:0]$ & $E_8/\mu_7(1,3,6)$ & $7$ & preserved & $\lct_p(X, B/8) = \frac{8}{15}$, $\delta_p(X) = \frac{216}{263}$ \\
$r = [0:1:0:0]$ & $\frac{1}{64}(1,39)$ (Wahl) & $8$ & smoothed & $\lct_r\!\bigl(X_0, \frac{8}{7}(x=0)\bigr) \le \frac{7}{15}$ \\
$q = [0:0:1:-1]$ & $\frac{1}{9}(7,1)$ & $9$ & preserved & $\lct_q(X, D') \ge \frac{7}{8}$, $\lct_q(X, B/8) = 8$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Corollary~\ref{cor:general-fibre}, the general fibre $X = \XX_t$ ($0 < |t| \ll 1$) of the partial $\QQ$-Gorenstein smoothing of Proposition~\ref{prop:Qg-family} is a klt del Pezzo surface with $K_X^2 = 1/63$ and precisely two singular points $p, q$ of the stated analytic types (see Table~\ref{tab:summary}). Proposition~\ref{prop:alpha} establishes $\alpha(X) = 8/15 \in (1/2, 2/3)$ with unique minimizing anticanonical $\QQ$-divisor $B/8$, and Proposition~\ref{prop:delta} proves $\delta(X) = \delta_X(E) = 216/263 < 1$ and K-unstability of $X$.
\end{proof}

\end{document}